\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\Aa}{\mathcal{A}}
\newcommand{\Ab}{\overline{\mathcal{A}}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\Rr}{\mathcal{R}}
\newcommand{\Com}{\operatorname{Com}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\opn}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\gl}{\hat\gamma}
\newcommand{\Gu}{\hat\Gamma}
\newcommand{\kh}{\hat k}
\newcommand{\eps}{\varepsilon}
\newcommand{\trel}{t_{\mathrm{rel}}}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\allowdisplaybreaks[1]
\title{Noise on a subset of the sites: quantum spin systems that relax at a rate independent of their size}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study quantum spin systems with bounded local couplings in which only some of the sites feel depolarising noise. The other, quiet sites form regions of bounded size and relax only because the Hamiltonian carries their information to a noisy site. We assume local observability: under the motion inside the regions, averaged over a fixed time, the couplings to the noisy sites fail to commute with an operator on the quiet sites by at least a fixed amount per region on which it acts. Under this condition we prove that every deviation from the completely mixed state decays exponentially in the Hilbert--Schmidt norm, with an explicit rate that depends on local data only and not on the number $N$ of sites. For $N$ qubits the mixing time is therefore $O(N+\log(1/\eta))$, where $\eta$ is the accuracy; a recent bound for repeating noise patterns on the Heisenberg chain is $O(N^2(N+\log(1/\eta)))$. If every noisy site touches at most one region, local observability is necessary and sufficient, uniformly in $N$, for decay with a rate and a prefactor independent of $N$, and a colouring rule on graphs gives a simple sufficient test. We verify the condition with explicit constants for the uniform Heisenberg chain with alternating noisy and quiet sites. We also prove lower bounds at fixed total noise rate $\Gamma$: for conserved magnetisation the relaxation time is at least $3N/(8\Gamma)$ for every placement of the noise. The proof uses a modified norm in which each correction is divided by the number of sites or regions on which an operator acts, so that only commutators of local terms remain.
\end{abstract}

\section{Introduction}

Let $N$ qubits interact through a Hamiltonian $H$ with couplings between neighbours on a graph, and let only the qubits in a set $S$ feel noise:
\begin{equation}\label{model}
\dot\rho=-i[H,\rho]+\sum_{j\in S}\gamma_j\sum_{a=x,y,z}\bigl(\sigma_j^a\rho\sigma_j^a-\rho\bigr).
\end{equation}
This is depolarising noise. It drives a single qubit to the completely mixed state. The other qubits are \emph{quiet}: they forget their initial state only because $H$ carries information to a noisy qubit. How do the relaxation time and the mixing time grow with $N$ when $S$ is only a part of the system?

\subsection*{Known results}
Heisenberg chains with noise on some of the sites were treated in \cite{choe}. If quiet intervals of a fixed length are separated by pairs of noisy spins, the mixing time to accuracy $\eta$ is shown there to be at most $CN^2(N+\log\frac1\eta)$ at fixed noise strength. For quiet intervals of three spins at fixed total noise rate there is one more factor $N$. For noise at one end of the chain the bound is $\exp(O(N\log N))(N+\log\frac1\eta)$. The optimal scaling with $N$ and the optimal placement of the noise are named there as open questions.

General decay theorems of hypocoercive type for open quantum systems are in \cite{fang,li}. They cover systems in which $H$ does not move operators inside the undamped part. With noise on all spins and a transverse field, \cite{fang} obtains $N^2(N+\log\frac1\eta)$. In \cite{own} this factor $N^2$ is removed for dephasing on all spins and a transverse field on every spin, again without motion inside the undamped part.

For noise on a part of a system, \cite{carlen} gives a necessary and sufficient criterion for a stationary state that commutes with $H$ to be the only one. A colouring rule on graphs tells when noise or control on some spins reaches all of them: see \cite{bg,beer} for a conserved number of excitations and \cite{bbbg} for general couplings in control theory, and also \cite{zf}. The results of \cite{carlen,bg,beer} do not give a rate that is uniform in $N$; for a chain cooled at one end \cite{beer} finds a rate of order $1/N^3$ in a reduced model.

Conditions for short mixing times in terms of the gap and the size of the slowest modes are given in \cite{zhou}. For strong noise at the ends of a chain, second-order perturbation theory leads there to a gap independent of $N$ and to a mixing time at most of order $N$. This is an estimate, not a rigorous bound, and it was argued in \cite{znidaric} that the gap is at most of order $1/N$ for noise at the boundary. Noise that forces convergence for every Hamiltonian is characterised in \cite{wolff}; by the criterion given there, no system with a quiet spin has this property.

\subsection*{Results}
Couplings, fields, the number of neighbours and the size of the regions are bounded, and the noise strengths lie between two fixed positive numbers. No coupling joins two quiet regions directly. The precise setting is in Section \ref{setting}.
\begin{enumerate}
\item \emph{Uniform decay} (Theorem \ref{main}). Under local observability every deviation from the completely mixed state is at most $\sqrt5e^{-\nu t}$ times its initial size in the Hilbert--Schmidt norm, where $\nu$ is explicit and does not depend on $N$. Hence $\tmix(\eta)=O(N+\log\frac1\eta)$.
\item \emph{When does the condition hold?} If every noisy site touches at most one region, it is equivalent, uniformly in $N$, to decay with a rate and a prefactor independent of $N$ (Proposition \ref{equiv}). It can then be tested region by region, and the colouring rule known as zero forcing is a sufficient test (Proposition \ref{zeroforcing}).
\item \emph{Shared noisy sites.} For the uniform Heisenberg chain with alternating noisy and quiet sites the condition holds with explicit constants (Proposition \ref{alt}). In other examples sharing destroys it.
\item \emph{Lower bounds} (Section \ref{lower}). Let $\Gamma=3\sum_j\gamma_j$ be the total noise rate. If the magnetisation is conserved, the relaxation time is at least $3N/(8\Gamma)$ for every placement. For bounded two-body couplings without this symmetry, relaxation and mixing time are still at least of order $N/\Gamma$ if the mean square of $H$ grows like $N$.
\end{enumerate}
To our knowledge these results are new: Theorem \ref{main}, the uniform statement in Proposition \ref{equiv}, the use of the colouring rule for a rate uniform in $N$, Proposition \ref{alt}, and the lower bounds in this form. Credits for the ingredients are given where they are used. From \cite{choe} we take the splitting into an undamped and a damped part, the averaged observation operator, the use of sectors of active quiet regions, the compensating term for the inner motion, and the argument that removes a chain layer by layer. The method of a modified norm is older, see \cite{fang,li} and the work cited there.

The difference from \cite{choe} lies in how the corrections are controlled. There the full Hamiltonian is bounded by its norm, which is of order $N$, and the compensating term by a product of norms of order $\sqrt N$; this leads to the factor $N^2$. Here both corrections are divided by the number of cells (noisy sites or quiet regions) on which an operator acts, and they are defined on the whole operator space. When the modified norm is differentiated, only commutators of local superoperators appear. Such a sum grows at most like the number of cells, so the division makes it bounded (Lemma \ref{local}).

The constants are far from sharp. The final state must be the completely mixed one; other stationary states, and dephasing on a part of the spins, are not covered.

\section{Setting}\label{setting}

\subsection*{Cells and operators}
Consider a finite set of sites with finite local dimensions. The sites are partitioned into \emph{cells}: noisy cells $j\in S$ and quiet \emph{regions} $r\in\Rr$. There is at least one of each. (Without quiet regions $\DD\ge\gl$ on traceless operators, and the decay rate is trivially at least $\gl$.) Operators carry the inner product $\ip xy=\tr(x^\dagger y)/\dim$ and its norm $\norm\cdot$, and $\opn\cdot$ is the operator norm. For superoperators $\norm\cdot$ is the norm induced by the Hilbert space of operators. For a cell $c$ let $E_cx=\frac1{d_c}(\tr_cx)\otimes1$ and $n_c=1-E_c$. The $n_c$ are commuting orthogonal projections. Put
\[\NN=\sum_{c\in S\cup\Rr}n_c,\qquad P=\prod_{j\in S}E_j,\qquad Q=1-P .\]
So $\NN$ counts the cells on which an operator is non-trivial, and $\NN\ge1$ on traceless operators. The range of $P$ consists of the operators supported on the quiet regions.

\subsection*{Hamiltonian}
Let $H=H_R+H_\partial+H_S$ with the following terms.
\begin{itemize}
\item $H_R=\sum_rH_r$, where $H_r$ is an arbitrary Hermitian operator on region $r$.
\item $H_S=\sum_eh_e$, where $e$ is one noisy cell or a pair of noisy cells.
\item $H_\partial=\sum_{(j,r)}h_{jr}$ with $h_{jr}=\sum_\alpha s_{j\alpha}V^r_{j\alpha}$. Here $(s_{j\alpha})_\alpha$ are Hermitian traceless operators on cell $j$, orthonormal for $\ip\cdot\cdot$, and the $V^r_{j\alpha}$ are Hermitian and traceless on region $r$.
\end{itemize}
No term contains two regions, or a noisy pair and a region. Terms on one cell belong to $H_R$ or $H_S$. For qubits with pair interactions a noisy cell is one noisy site, the regions are the connected components of the quiet sites, and the $s_{j\alpha}$ are Pauli matrices. We call $j$ and $r$ adjacent if $h_{jr}\ne0$. Let $N(j)$ be the set of regions adjacent to $j$, $N(r)$ the set of noisy cells adjacent to $r$, and $V_{j\alpha}=\sum_rV^r_{j\alpha}$.

\subsection*{Noise}
Let $\DD=\sum_j\DD_j$, where $\DD_j$ acts on cell $j$, is self-adjoint and satisfies $\gl n_j\le\DD_j\le\Gu n_j$ with $0<\gl\le\Gu$. For the depolarising noise in \eqref{model}, $\DD_j=4\gamma_jn_j$. The generator in the Heisenberg picture is
\[\LL x=i[H,x]-\DD x .\]
For states $H$ is replaced by $-H$. The two generators are adjoint to each other, so $\norm{e^{t\LL}}$ on traceless operators is the same for both, and all bounds in this norm hold for both. $\LL$ preserves the traceless operators, and from now on $x$ is traceless. We write $\ad_Ax=[A,x]$; for Hermitian $A$ this superoperator is self-adjoint.

\subsection*{A basic fact}
If $A$ is supported on a set $Y$ of cells and $n_Y:=1-\prod_{c\in Y}E_c$, then
\begin{equation}\label{basic}
\ad_A=n_Y\ad_A=\ad_An_Y ,
\end{equation}
because $\ad_A$ annihilates operators that are trivial on $Y$, and the partial trace over $Y$ of a commutator with $A$ is zero. If $Y$ is one cell, $\ad_A$ commutes with every $n_c$. If $Y=\{c,c'\}$, then $\ad_A$ commutes with $n_{c''}$ for $c''\notin Y$ and maps the range of $n_Y$, on which $n_c+n_{c'}\in\{1,2\}$, to itself; so it changes $\NN$ by $-1$, $0$ or $1$.

Consequently $\ad_{H_R}$ commutes with all $n_c$ and with $P$, $\NN$ and $\DD$. Moreover $\ad_{H_S}P=P\ad_{H_S}=0$, and $P\ad_{H_\partial}P=0$ because $\tr s_{j\alpha}=0$. Let $C=\ad_{H_\partial}$ on $\Ran P$. Then
\begin{equation}\label{C}
Cu=\sum_{j\alpha}s_{j\alpha}\otimes[V_{j\alpha},u],\qquad\norm{Cu}^2=\ip u{\Aa u},\qquad\Aa=\sum_j\Aa_j,\quad\Aa_j=\sum_\alpha(\ad_{V_{j\alpha}})^2 .
\end{equation}
The operator $\Aa_j$ is defined on all operators and acts on the regions in $N(j)$ only. By \eqref{basic} each $\ad_{V^r_{j\alpha}}$ commutes with all $n_c$, so $\Aa_j$ commutes with all $n_c$, with $P$, $\NN$ and $\DD$.

\subsection*{Averages}
For $T>0$ let $\Aa_{j,s}=e^{-is\ad_{H_R}}\Aa_je^{is\ad_{H_R}}$. This also acts on $N(j)$ only, because $e^{is\ad_{H_R}}$ is a product over regions. Let $\Aa_s=\sum_j\Aa_{j,s}$ and
\[\Ab=\frac1T\int_0^T\Aa_s\,ds,\qquad K=\sum_jK_j,\qquad K_j=-\frac1T\int_0^T(T-s)\Aa_{j,s}\,ds\le0 .\]
All of these commute with all $n_c$, with $P$, $\NN$ and $\DD$. As $\frac d{ds}\Aa_s=[\Aa_s,i\ad_{H_R}]$, integration by parts gives
\begin{equation}\label{K}
[K,i\ad_{H_R}]=-\frac1T\int_0^T(T-s)\frac{d\Aa_s}{ds}\,ds=\Aa-\Ab .
\end{equation}

\subsection*{Local observability}
Our hypothesis is:
\begin{quote}
(O)\quad There are $T,\kappa>0$ with $\Ab\ge\kappa\NN$ on the traceless part of $\Ran P$.
\end{quote}
Explicitly, for all traceless operators $u$ on the quiet regions,
\[\frac1T\int_0^T\sum_{j\alpha}\norm{[V_{j\alpha},e^{is\ad_{H_R}}u]}^2ds\ge\kappa\ip u{\NN u} .\]

\subsection*{Local constants}
Let $p_j=|N(j)|$, and let $\beta_e=\norm{\ad_{h_e}}$, the difference of the largest and the smallest eigenvalue of $h_e$. Here $e$ runs over the terms of $H_S$ and of $H_\partial$. Define
\begin{itemize}
\item $\Lambda=\max_r\sum_{j\in N(r)}p_j\norm{\sum_\alpha(\ad_{V^r_{j\alpha}})^2}$, and $\Lambda_1$ by the same formula with $i[H_r,V^r_{j\alpha}]$ in place of $V^r_{j\alpha}$;
\item $h=\max_j\opn{\sum_rh_{jr}}$, $b_S=\max_{j\in S}\sum_{e\subset S,\,e\ni j}\beta_e$, and $b=\max_c\sum_{e\ni c}\beta_e$ over the terms of $H_\partial$ and $H_S$;
\item $b_2=\max_c\sum2\norm{K_j}\beta_e$, where the sum is over pairs $(j,e)$ such that $e=(j',r)$ is a term of $H_\partial$ with $r\in N(j)$ and $c\in N(j)\cup\{j'\}$;
\item $\kh=T\Lambda/2$ and $\theta=(2+\sqrt2)\,b_2+(1+\sqrt2)\,\kh b$;
\item $M=\sqrt{\Lambda_1}+\sqrt2\Lambda+(2h+\sqrt2b_S+\Gu)\sqrt\Lambda+2\theta$;
\item $B=2\kh+\frac1{\gl}\Bigl(\dfrac{M^2}{2\kappa}+2\Lambda+\theta\Bigr)$.
\end{itemize}
If every cell interacts with at most $\Delta$ others and all $\opn{h_e},\opn{H_r},\opn{h_{jr}}$ are at most $J_0$, then all these constants except $B$ are bounded in terms of $\Delta$, $J_0$, $T$, $\Gu$ and the local dimensions, and $B$ in terms of these, $\gl$ and $\kappa$.

\section{Three lemmas}

\begin{lemma}\label{l1}
On all operators $0\le\Aa_s\le\Lambda\NN$. Hence $0\le\Ab\le\Lambda\NN$ and $0\le-K\le\kh\NN$. Also $\sum_{j\alpha}\norm{[[H_R,V_{j\alpha}],x]}^2\le\Lambda_1\ip x{\NN x}$. In particular $\kappa\le\Lambda$.
\end{lemma}
\begin{proof}
By the Cauchy--Schwarz inequality
\begin{align*}
\ip x{\Aa x}&\le\sum_jp_j\sum_{r\in N(j)}\sum_\alpha\norm{[V^r_{j\alpha},x]}^2=\sum_r\sum_{j\in N(r)}p_j\ip{n_rx}{\sum_\alpha(\ad_{V^r_{j\alpha}})^2n_rx}\\
&\le\Lambda\sum_r\norm{n_rx}^2\le\Lambda\ip x{\NN x}.
\end{align*}
Conjugation by $e^{is\ad_{H_R}}$ preserves this bound, since it commutes with $\NN$. Integrate with the weights $1/T$ and $(T-s)/T$. For the second claim, $[H_R,V_{j\alpha}]=\sum_r[H_r,V^r_{j\alpha}]$, and $i$ times each summand is a Hermitian operator on one region; the same proof applies.
\end{proof}

\begin{lemma}[local sums]\label{local}
Let $b_i$ be superoperators and $Y_i$ sets of cells with $b_i=n_{Y_i}b_i=b_in_{Y_i}$, and let $\beta=\max_c\sum_{i:c\in Y_i}\norm{b_i}$. Then
\[\Bigl|\ip w{\sum_ib_ix}\Bigr|\le\beta\ip w{\NN w}^{1/2}\ip x{\NN x}^{1/2} .\]
So the part of $\sum_ib_i$ that maps $\{\NN=n\}$ to $\{\NN=n'\}$ has norm at most $\beta\sqrt{nn'}$.
\end{lemma}
\begin{proof}
$|\ip w{b_ix}|\le\norm{b_i}\,\norm{n_{Y_i}w}\,\norm{n_{Y_i}x}$. Sum over $i$ with the Cauchy--Schwarz inequality and use $\sum_i\norm{b_i}n_{Y_i}\le\sum_i\norm{b_i}\sum_{c\in Y_i}n_c\le\beta\NN$.
\end{proof}

\begin{lemma}\label{l3}
Let $a=\ad_{H_\partial}+\ad_{H_S}$. On traceless operators:
\begin{enumerate}[label=(\roman*)]
\item $\norm{[K\NN^{-1},a]}\le\theta$;
\item for traceless $u\in\Ran P$ and $v=C\NN^{-1}u$,
\begin{gather*}
\norm v\le\sqrt\Lambda\norm u,\qquad\norm{\DD v}\le\Gu\sqrt\Lambda\norm u,\qquad\norm{\ad_{H_S}v}\le\sqrt2\,b_S\sqrt\Lambda\norm u,\\
\norm{\ad_{[H_R,H_\partial]}\NN^{-1}u}\le\sqrt{\Lambda_1}\norm u,\qquad\norm{Q\ad_{H_\partial}v}\le(\sqrt2\Lambda+2h\sqrt\Lambda)\norm u .
\end{gather*}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By \eqref{basic} $a=a_1+a_0+a_{-1}$, where $a_k$ raises $\NN$ by $k$. As $K$ and $\NN$ commute,
\[[K\NN^{-1},a_k]=[K,a_k]\NN^{-1}+K[\NN^{-1},a_k] .\]

\emph{First term.} $K_j$ commutes with $\ad_{h_e}$ unless $e=(j',r)$ with $r\in N(j)$. The commutator $[K_j,\ad_{h_e}]$ satisfies the hypothesis of Lemma \ref{local} with $Y=N(j)\cup\{j'\}$, because both factors annihilate operators that are trivial on $Y$ and have their range in $\Ran n_Y$. Its norm is at most $2\norm{K_j}\beta_e$. So $[K,a]$ satisfies Lemma \ref{local} with $\beta=b_2$, and since $K$ preserves $\NN$, $[K,a_k]$ is its part with shift $k$. From $\NN=n$ to $\NN=n+k$ the norm of $[K,a_k]\NN^{-1}$ is at most $b_2\sqrt{(n+k)/n}$, that is at most $\sqrt2b_2$ for $k=1$ and at most $b_2$ for $k=0,-1$. Different $n$ are mapped to different $n+k$, so this bounds the whole norm. The sum over $k$ is $(2+\sqrt2)b_2$.

\emph{Second term.} On $\{\NN=n\}$ we have $[\NN^{-1},a_k]=\bigl(\frac1{n+k}-\frac1n\bigr)a_k=-\frac k{n(n+k)}a_k$. By Lemma \ref{local} $\norm{a_k}\le b\sqrt{n(n+k)}$ there, and $\norm K\le\kh(n+k)$ on $\{\NN=n+k\}$. The product is at most $\kh b\sqrt{(n+k)/n}$ for $k=\pm1$ and zero for $k=0$. The sum is at most $(1+\sqrt2)\kh b$.

(ii) First, $\norm v^2=\ip{\NN^{-1}u}{\Aa\NN^{-1}u}\le\Lambda\ip u{\NN^{-1}u}\le\Lambda\norm u^2$. Write $v=\sum_jv_j$ with $v_j=\sum_\alpha s_{j\alpha}\otimes[V_{j\alpha},\NN^{-1}u]$. The operator $v_j$ is non-trivial on the noisy cell $j$ and on no other noisy cell. So the $v_j$ are orthogonal and $\DD v=\sum_j\DD_jv_j$, which gives the second bound. For the third, use Lemma \ref{local} with $\NN_S=\sum_{j\in S}n_j$ in place of $\NN$ (the proof is the same) and $\beta=b_S$; on $v$ we have $\NN_S=1$ and on the image $\NN_S\le2$. For the fourth, $[H_R,H_\partial]=\sum s_{j\alpha}[H_R,V_{j\alpha}]$; use the orthogonality of the $s_{j\alpha}$ and Lemma \ref{l1}.

For the last bound let $h_k=\sum_\beta s_{k\beta}V_{k\beta}$, so that $H_\partial=\sum_kh_k$, and put $u'=\NN^{-1}u$ and $w_{j\alpha}=[V_{j\alpha},u']$. The part of $\ad_{H_\partial}v$ with $k\ne j$ is
\[\sum_{j<k}\sum_{\alpha\beta}s_{j\alpha}s_{k\beta}\bigl([V_{k\beta},w_{j\alpha}]+[V_{j\alpha},w_{k\beta}]\bigr).\]
Its terms are orthogonal, so its squared norm is at most
\[2\sum_{j\alpha}\sum_{k\beta}\norm{[V_{k\beta},w_{j\alpha}]}^2\le2\Lambda\sum_{j\alpha}\ip{w_{j\alpha}}{\NN w_{j\alpha}}=2\Lambda\sum_{j\alpha}\norm{[V_{j\alpha},\NN^{1/2}u']}^2\le2\Lambda^2\norm{\NN u'}^2=2\Lambda^2\norm u^2,\]
since $\ad_{V_{j\alpha}}$ commutes with $\NN$. The part with $k=j$ is, after applying $Q$, $\sum_jQ\ad_{h_j}v_j$. The $j$-th term is non-trivial on the noisy cell $j$ only, so these terms are orthogonal, and the squared norm is at most $\sum_j(2h)^2\norm{v_j}^2\le4h^2\Lambda\norm u^2$.
\end{proof}

\section{The main theorem}

\begin{theorem}\label{main}
Under {\rm(O)}, for every traceless $x$ and every $t\ge0$
\[\norm{e^{t\LL}x}\le\sqrt5\,e^{-\nu t}\norm x,\qquad\nu=\frac\kappa{5B} .\]
So all non-zero eigenvalues of $\LL$ have real part at most $-\nu$, and $\nu$ depends on local data only, not on $N$.
\end{theorem}
\begin{proof}
Let $x(t)=e^{t\LL}x=g+y$ with $g=Px(t)$, $y=Qx(t)$, and $q^2=\ip y{\DD y}\ge\gl\norm y^2$. By Section~\ref{setting}
\[g'=i\ad_{H_R}g+iP\ad_{H_\partial}y,\qquad y'=iCg+iQ\ad_Hy-\DD y,\qquad\bigl(\tfrac12\norm x^2\bigr)'=-q^2 .\]

\emph{First correction.} Let $F=\Rea\ip{iC\NN^{-1}g}y$. Its derivative consists of the following terms.
\begin{enumerate}
\item $\ip{iC\NN^{-1}g}{iCg}=\ip g{\Aa\NN^{-1}g}$.
\item $\Rea\ip{iC\NN^{-1}g}{iQ\ad_Hy}+\Rea\ip{iC\NN^{-1}i\ad_{H_R}g}y=\Rea\ip{(Q\ad_HC-C\ad_{H_R})\NN^{-1}g}y$. On $\Ran P$ we have $Q\ad_HC-C\ad_{H_R}=\ad_{[H_R,H_\partial]}+\ad_{H_S}C+Q\ad_{H_\partial}C$. By Lemma \ref{l3}(ii) the modulus is at most $(\sqrt{\Lambda_1}+\sqrt2b_S\sqrt\Lambda+\sqrt2\Lambda+2h\sqrt\Lambda)\norm g\norm y$.
\item $|\ip{C\NN^{-1}g}{\DD y}|\le\Gu\sqrt\Lambda\norm g\norm y$.
\item $\Rea\ip{iC\NN^{-1}iP\ad_{H_\partial}y}y=-\norm{\NN^{-1/2}P\ad_{H_\partial}y}^2$. Its modulus is at most $\Lambda\norm y^2$, because $\NN^{-1/2}P\ad_{H_\partial}Q$ is the adjoint of $C\NN^{-1/2}$ and $\norm{C\NN^{-1/2}}^2\le\Lambda$ by Lemma \ref{l1}.
\end{enumerate}
With $M_1=M-2\theta$ this gives
\begin{equation}\label{F}
-F'\le-\ip g{\Aa\NN^{-1}g}+M_1\norm g\norm y+\Lambda\norm y^2 .
\end{equation}

\emph{Second correction.} Let $G=\ip x{K\NN^{-1}x}\le0$. As $i\ad_H$ is skew-adjoint,
\[G'=\ip x{[K\NN^{-1},i\ad_H]x}-2\ip x{\DD K\NN^{-1}x} .\]
By \eqref{K} the part with $H_R$ is $\ip x{(\Aa-\Ab)\NN^{-1}x}$. This operator commutes with $P$, so the form splits, and on $y$ it is at most $\Lambda\norm y^2$ by Lemma \ref{l1} and $\Ab\ge0$. For the part with $a=\ad_{H_\partial}+\ad_{H_S}$ note that $PaP=0$ and that $P$ commutes with $K\NN^{-1}$. So there is no contribution from the pair $(g,g)$, and by Lemma \ref{l3}(i) this part is at most $2\theta\norm g\norm y+\theta\norm y^2$. Finally $\DD$ commutes with $-K\NN^{-1}$, whose spectrum lies in $[0,\kh]$, so the last term is at most $2\kh q^2$. Together
\begin{equation}\label{G}
G'\le\ip g{(\Aa-\Ab)\NN^{-1}g}+2\theta\norm g\norm y+(\Lambda+\theta)\norm y^2+2\kh q^2 .
\end{equation}

\emph{Sum.} Let $\EE=\frac12\norm x^2-\eps F+\eps G$ with $\eps=1/(2B)$. When \eqref{F} and \eqref{G} are added, the terms with $\Aa$ cancel, and $-\ip g{\Ab\NN^{-1}g}\le-\kappa\norm g^2$ by (O), because $\Ab$ and $\NN$ commute. So
\begin{align*}
\EE'&\le-q^2+\eps\bigl(-\kappa\norm g^2+M\norm g\norm y+(2\Lambda+\theta)\norm y^2+2\kh q^2\bigr)\\
&\le-q^2-\tfrac12\eps\kappa\norm g^2+\eps Bq^2=-\tfrac12q^2-\tfrac12\eps\kappa\norm g^2,
\end{align*}
where we used $M\norm g\norm y\le\frac12\kappa\norm g^2+\frac{M^2}{2\kappa}\norm y^2$ and $\norm y^2\le q^2/\gl$. As $B\ge2\Lambda/\gl$ and $\kappa\le\Lambda$, we have $\eps\kappa\le\gl/4$, so $\EE'\le-\frac12\eps\kappa\norm x^2$.

\emph{Comparison of norms.} We have $|F|\le\sqrt\Lambda\norm g\norm y\le\frac12\sqrt\Lambda\norm x^2$. From $M\ge\Gu\sqrt\Lambda\ge\gl\sqrt\Lambda$ and $\kappa\le\Lambda$ we get $B\ge2\Lambda/\gl+\gl/2\ge2\sqrt\Lambda$, so $\eps\sqrt\Lambda\le\frac14$. From $B\ge2\kh$ we get $\eps\kh\le\frac14$. Hence $\frac18\norm x^2\le\EE\le\frac58\norm x^2$. So $\EE'\le-\frac45\eps\kappa\EE$ and $\norm{x(t)}^2\le5e^{-\frac45\eps\kappa t}\norm x^2$, that is $\nu=\frac25\eps\kappa=\kappa/(5B)$.
\end{proof}

\begin{corollary}[mixing time]\label{mix}
For $N$ qubits let $\tmix(\eta)=\inf\{t:\frac12\norm{\rho_t-2^{-N}}_1\le\eta\text{ for all }\rho_0\}$. Under {\rm(O)}
\[\tmix(\eta)\le\frac1\nu\Bigl(\frac N2\log2+\log\frac{\sqrt5}{2\eta}\Bigr)=O\Bigl(N+\log\frac1\eta\Bigr)\qquad(0<\eta<1).\]
\end{corollary}
\begin{proof}
For $z=2^N\rho_0-1$ we have $\norm z^2=2^N\tr\rho_0^2-1\le2^N$, and $\norm{\rho_t-2^{-N}}_1\le\norm{z_t}$ by the Cauchy--Schwarz inequality, where $z_t=2^N\rho_t-1$.
\end{proof}

\begin{corollary}[dependence on the noise strength]\label{noise}
Fix the Hamiltonian data, $T$ and $\kappa$, and let $\Gu\le c_0\gl$. There are $c_1,c_2>0$, independent of $N$, with $\nu\ge c_1\gl$ for $\gl\le1$ and $\nu\ge c_2/\gl$ for $\gl\ge1$.
\end{corollary}
\begin{proof}
$M$ is affine in $\Gu$. So $\gl B$ is bounded for $\gl\le1$, and $B=O(\gl)$ for $\gl\ge1$.
\end{proof}

\section{When does local observability hold?}

\subsection{Every noisy cell touches at most one region}

Let $p_j\le1$ for all $j$. Then $\Ab=\sum_r\Ab^{(r)}$, where $\Ab^{(r)}$ acts on region $r$. Let $\Com_r$ be the set of all operators $u$ on region $r$ with $[V^r_{j\alpha},e^{is\ad_{H_r}}u]=0$ for all $j\in N(r)$, all $\alpha$ and all real $s$. This is a $*$-algebra that is invariant under $e^{is\ad_{H_r}}$.

\begin{proposition}\label{equiv}
Let $p_j\le1$ for all $j$.
\begin{enumerate}[label=(\roman*)]
\item {\rm(O)} holds with $\kappa=\min_r\kappa_r$, if this is positive, where $\kappa_r=\kappa_r(T)$ is the smallest eigenvalue of $\Ab^{(r)}$ on traceless operators of region $r$. Moreover $\kappa_r>0$ for one $T$, equivalently for every $T$, if and only if $\Com_r=\C1$.
\item If $\Com_r\ne\C1$ for some $r$, there is a traceless $x\ne0$ with $\norm{e^{t\LL}x}=\norm x$ for all $t$.
\item Consider a family of systems with uniformly bounded local dimensions, region sizes, numbers of neighbours and interaction norms, and with $\gl\ge\mathrm{const}>0$ and $\Gu\le\mathrm{const}$. The following are equivalent: there are $C_0,\nu>0$ with $\norm{e^{t\LL}x}\le C_0e^{-\nu t}\norm x$ for all systems, all $t\ge0$ and all traceless $x$; there are $T,\kappa>0$ with $\kappa_r(T)\ge\kappa$ for all regions of all systems.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\Ab^{(r)}\ge\kappa_rn_r$; sum over $r$ and use $\sum_rn_r=\NN$ on $\Ran P$. We have $\ip u{\Ab^{(r)}u}=0$ if and only if the continuous integrand vanishes on $[0,T]$. It is analytic in $s$, so this holds if and only if it vanishes for all $s$.

(ii) Take a traceless $u\ne0$ in $\Com_r$ and $u_t=e^{it\ad_{H_r}}u$. Then $\DD u_t=0$, $\ad_{H_S}u_t=0$ and $Cu_t=0$, so $u_t$ solves $x'=\LL x$ and has constant norm.

(iii) The second statement implies the first by Theorem \ref{main}. The converse is Proposition \ref{nec} below, applied to operators of one region, where $\NN=1$.
\end{proof}

Part (iii) is about decay with a uniform prefactor $C_0$. We do not prove that a uniform spectral gap alone, with $C_0$ growing with $N$, forces $\kappa_r(T)\ge\kappa$.

For a single system, parts (i) and (ii) say that every traceless operator relaxes if and only if all $\Com_r$ are trivial. This follows from \cite[Theorem 3]{carlen}: if noise on a part $A$ relaxes $A$ by itself to a unique positive state, a stationary state that commutes with $H$ is the only one if and only if no traceless Hermitian operator on the rest commutes with $H$. Here $A$ consists of all noisy cells and the state is $1/\dim$. The two conditions agree. If $\Com_r\ne\C1$, take $u\in\Com_r\setminus\C1$ with $[H_r,u]=\omega u$. For $\omega=0$ the traceless part of $u$ commutes with $H_r$. For $\omega\ne0$ the operator $u^\dagger u\in\Com_r$ commutes with $H_r$, and it is not a scalar $c$: otherwise $c>0$, $uu^\dagger=c$ and $u^\dagger H_ru=c(H_r+\omega)$, and the trace would give $c\omega=0$. Taking Hermitian and anti-Hermitian parts gives a Hermitian operator, and elements of $\Com_r$ that commute with $H_r$ commute with $H$. Conversely, if all $\Com_r=\C1$ and $X$ is a traceless operator on the quiet regions with $[H,X]=0$, then $\Ab X=0$ and hence $X=0$. New is the uniform statement (iii).

\begin{proposition}[necessary condition for any $p_j$]\label{nec}
If $\norm{e^{T\LL}x}\le\frac12\norm x$ for all traceless $x$, then $\Ab\ge\frac1{4T^2}$ on the traceless part of $\Ran P$, where $\Ab$ is the average over $[0,T]$. If $\norm{e^{t\LL}x}\le C_0e^{-\nu t}\norm x$ for all $t$ and all traceless $x$, this applies with $T=\log(2C_0)/\nu$.
\end{proposition}
\begin{proof}
Let $u\in\Ran P$ be traceless and $W_t=e^{it\ad_{H_R}}$. Since $(\LL-i\ad_{H_R})W_su=iCW_su$, Duhamel's formula gives
\[\norm{e^{T\LL}u-W_Tu}\le\int_0^T\norm{CW_su}\,ds\le\Bigl(T\int_0^T\norm{CW_su}^2ds\Bigr)^{1/2}=T\ip u{\Ab u}^{1/2} .\]
The left side is at least $\norm u-\frac12\norm u$.
\end{proof}

\begin{proposition}[qubits on a graph]\label{zeroforcing}
Consider qubits on a graph with couplings $h_{ik}=\sum_{ab}M^{ik}_{ab}\sigma_i^a\sigma_k^b$, where the real matrix $M^{ik}$ has rank at least 2 on every edge (for example Heisenberg, XXZ, XY, or XYZ with two non-zero couplings), and with any fields on single sites. Let $p_j\le1$ for all $j$. Suppose that the noisy neighbours of the region $r$ force $r$ in the following sense. Start with the set $\Phi$ of noisy sites adjacent to $r$; if a site of $\Phi$ has exactly one neighbour in $r\setminus\Phi$, add this neighbour to $\Phi$; repeat. In the end $r\subset\Phi$. Then $\Com_r=\C1$.

Consequently, if every region is forced in this way, degrees and region sizes are bounded, couplings and fields lie in a compact set on which the ranks stay at least 2, and the noise strengths lie in a fixed interval $[\gl,\Gu]$ with $\gl>0$, then Theorem \ref{main} holds with constants independent of $N$.
\end{proposition}
\begin{proof}
Let $u\in\Com_r$. We claim that $u$ is trivial on every forced quiet site. Suppose that this holds for all elements of $\Com_r$ on the current set $\Phi$, and that $i\in\Phi$ has exactly one neighbour $l$ in $r\setminus\Phi$.

If $i$ is noisy, then $[V^r_{ia},u]=0$ and $V^r_{ia}=\sum_bM^{il}_{ab}\sigma_l^b$ plus terms on quiet sites of $\Phi$, which commute with $u$. If $i$ is quiet, then $u'=[H_r,u]\in\Com_r$ as a derivative of the flow, so $u'$ is trivial at $i$. The terms of $H_r$ inside $\Phi$ commute with $u$. The part of $u'$ that is non-trivial at $i$ is $\sum_a\sigma_i^a\otimes[\sum_bM^{il}_{ab}\sigma_l^b,u]$, so each of these commutators vanishes. In both cases $u$ commutes with $\sum_bM^{il}_{ab}\sigma_l^b$ for $a=1,2,3$. These operators span at least two dimensions, and two linearly independent real combinations of Pauli matrices generate the full matrix algebra. So $u$ is trivial at $l$.

For the uniform statement note that $\kappa_r(1)$ is continuous and positive as a function of the couplings and fields on a compact set, and that there are finitely many graphs for a region and its neighbours.
\end{proof}

The spreading rule itself is known: first for the local control of spin networks with conserved excitation number \cite{bg}, then for general couplings in control theory \cite{bbbg}, where the criterion depends only on the topology of the couplings; see also \cite{zf}. In graph theory it is called zero forcing. In \cite{beer} it is used for cooling through some of the spins, where it gives a unique final state. New here, to our knowledge, is only its use for a decay rate uniform in $N$.

For a chain, under the conditions of the second part of Proposition \ref{zeroforcing}, the proposition covers every pattern in which each region has a noisy neighbour, at one end or at both, that it does not share with another region, if all other noisy sites also touch at most one region. The lower bound on the couplings is needed. For three spins in the order noisy, quiet, quiet, with Heisenberg couplings, noise strength 1 and first coupling 1, an inner coupling of $1$, $0.1$ and $0.01$ gives the relaxation times $1.57$, $13.5$ and $1161$ (computed in floating point).

\subsection{Noisy sites shared by regions}

If a noisy cell touches two regions, (O) can fail although each region alone is observable. For three spins in the order quiet, noisy, quiet with equal isotropic exchange couplings, $\sigma_1\cdot\sigma_3$ is conserved. We give two criteria.

\begin{proposition}[clusters]\label{cluster}
Suppose that for every region $r$ there is a set $S_r$ of noisy cells with $\sum_{j\in S_r}\Ab_j\ge\kappa_0n_r$ on $\Ran P$, where $\Ab_j=\frac1T\int_0^T\Aa_{j,s}ds$, and that every $j$ lies in at most $m$ of the sets $S_r$. Then {\rm(O)} holds with $\kappa=\kappa_0/m$. For one cluster such a $\kappa_0>0$ exists if and only if every operator $u$ on the regions that touch $S_r$ with $\Ab_ju=0$ for all $j\in S_r$ is trivial on $r$.
\end{proposition}
\begin{proof}
Sum the inequality over $r$. The second part holds because the $\Ab_j$ commute with $n_r$ and the dimension is finite.
\end{proof}

\begin{proposition}[alternating chain]\label{alt}
Consider the isotropic chain $H=J\sum_i\sigma_i\cdot\sigma_{i+1}$ with $J\ne0$, in which noisy and quiet sites alternate, with at least 4 sites or a noisy end. Then {\rm(O)} holds with $\kappa=4J^2$ if at least one end site is noisy, and with $\kappa=2J^2$ if both ends are quiet and there are at least 3 quiet sites. There is no motion inside the regions, so $\Ab=\Aa$ for every $T$, and one may let $T\to0$. For noise of strength $\gamma$ at each noisy site Theorem \ref{main} holds with
\[\nu=\frac{4\kappa\gamma}{5\bigl(M^2/(2\kappa)+64J^2\bigr)},\qquad M=32\sqrt2J^2+(8|J|+4\gamma)\sqrt{32}\,|J| .\]
\end{proposition}
\begin{proof}
On the operators $\operatorname{span}\{1\}\oplus\operatorname{span}\{\sigma^a\}$ of a quiet site $i$ we have $\ad_{\sigma_i^a}=2L_i^a$, where $L_i$ is the direct sum of a spin 0 and a spin 1. So $\Aa=4J^2\sum_j\sum_a\bigl(\sum_{i\in N(j)}L_i^a\bigr)^2$. A sector is given by the set $X$ of quiet sites on which the operator is traceless, and $L_i=0$ for $i\notin X$. The set $X$ splits into runs of consecutive quiet sites, and $\Aa$ is a sum over the runs, since a noisy site between a member and a non-member of $X$ sees one spin only. A run of $\ell$ spins 1 with $e\in\{0,1,2\}$ further noisy neighbours at its ends contributes $4J^2$ times
\[\sum_{i<\ell}(L_i+L_{i+1})^2+2e=4(\ell-1)+2\sum_{i<\ell}L_i\cdot L_{i+1}+2e .\]
One bond $L_i\cdot L_{i+1}$ is at least $-2$. Two neighbouring bonds satisfy $L_2\cdot(L_1+L_3)\ge-3$; the minimum has total spin 1 and $L_1+L_3$ of spin 2, with the value $\frac12(2-6-2)$. Group the $\ell-1$ bonds in pairs. The sum of the bonds is at least $-\frac32(\ell-1)$ for odd $\ell$ and at least $-\frac32(\ell-2)-2$ for even $\ell$. So the run gives at least $\ell-1+2e$ for odd $\ell$ and at least $\ell-2+2e$ for even $\ell$. For $e\ge1$ this is at least $\ell$. The case $e=0$ occurs only if the run consists of all quiet sites and both ends of the chain are quiet; for $\ell\ge3$ the value is then at least $\ell/2$. A run of length $\ell$ contributes $\ell$ to $\NN$, so summing over the runs gives $\kappa$.

For the constants: a region has at most 2 noisy neighbours, $p_j\le2$, and $\sum_a(\ad_{J\sigma^a})^2=8J^2$ on traceless operators, so $\Lambda\le32J^2$. The operator $\sigma\cdot\sigma'+\sigma\cdot\sigma''$ has the eigenvalues $2,0,-4$, so $h\le4|J|$. Also $\Lambda_1=b_S=0$ and $\Gu=\gl=4\gamma$. As $\kh,\theta\to0$ for $T\to0$, the stated $\nu$ is the limit of the rates in Theorem \ref{main}, with $\Lambda$ and $h$ replaced by their upper bounds.
\end{proof}

\section{Lower bounds, and sparse noise at fixed total rate}\label{lower}

In this section we consider qubits, any Hermitian $H$, and depolarising noise with arbitrary rates $\gamma_j\ge0$ on arbitrary sites, so that $\DD=4\sum_j\gamma_jn_j$. Let $\Gamma=3\sum_j\gamma_j>0$ be the total rate, $S=\{j:\gamma_j>0\}$ and $k=|S|$. Let $\trel=\inf\{t:\norm{e^{t\LL}x}\le\frac12\norm x\text{ for all traceless }x\}$.

\begin{theorem}\label{low}
Let $X\ne0$ be Hermitian and traceless with $[H,X]=0$, for example $X=H-2^{-N}\tr H$. For every placement and every distribution of the rates
\[\trel\ge\frac{3\norm X^2}{8\Gamma\max_{j\in S}\norm{n_jX}^2},\qquad\tmix(\eta)\ge\frac{3(1-2\eta)\opn X}{4\Gamma\max_{j\in S}\opn{n_jX}}\quad(0<\eta<\tfrac12).\]
If a maximum is zero, $X$ is conserved and both times are infinite.
\end{theorem}
\begin{proof}
Let $x(t)=e^{t\LL}X$ and $\varphi=\ip X{x(t)}/\norm X^2$, which is real with $\varphi(0)=1$. As $\ad_HX=0$,
\[-\norm X^2\varphi'=\ip{\DD X}x=4\sum_j\gamma_j\ip{n_jX}{n_jx}\le4\Bigl(\sum_j\gamma_j\norm{n_jX}^2\Bigr)^{1/2}\Bigl(\sum_j\gamma_j\norm{n_jx}^2\Bigr)^{1/2}\le2\Bigl(\frac{a\Gamma}3\Bigr)^{1/2}q\]
with $a=\max_{j\in S}\norm{n_jX}^2$ and $q^2=\ip x{\DD x}=4\sum_j\gamma_j\norm{n_jx}^2$; we used $\sum_j\gamma_j\norm{n_jX}^2\le a\Gamma/3$. Since $\int_0^tq^2\le\frac12\norm X^2$, the Cauchy--Schwarz inequality gives $1-\varphi(t)\le\bigl(2a\Gamma t/(3\norm X^2)\bigr)^{1/2}$. At $t=\trel$ we have $\varphi\le\frac12$.

For the second bound start in an eigenstate of $X$ whose eigenvalue has modulus $\opn X$. Then $|\frac d{dt}\tr\rho_tX|=|\tr\rho_t\DD X|\le4\sum_j\gamma_j\opn{n_jX}\le\frac{4\Gamma}3\max_{j\in S}\opn{n_jX}$. At $t=\tmix(\eta)$ we have $|\tr\rho_tX|\le\opn X\norm{\rho_t-2^{-N}}_1\le2\eta\opn X$.
\end{proof}

\begin{corollary}[conserved magnetisation]\label{mag}
If $m=\sum_i\sigma_i^z$ commutes with $H$, for example for XXZ couplings with a common axis and fields along it, then for every placement and all rates
\[\trel\ge\frac{3N}{8\Gamma},\qquad\tmix(\eta)\ge\frac{3(1-2\eta)N}{4\Gamma} .\]
\end{corollary}
\begin{proof}
Take $X=m$ in Theorem \ref{low}. Both norms of $n_jm=\sigma_j^z$ are 1, and $\norm m^2=\opn m=N$.
\end{proof}

\begin{corollary}[two-body Hamiltonians without symmetry]\label{nosym}
Let $H=\sum_if_i\cdot\sigma_i+\sum_eh_e$ on a graph of degree at most $\Delta$, where $h_e$ is traceless in each of its two sites, $|f_i|\le f$, $\norm{h_e}\le J$, and $\norm H^2\ge c_HN$ with $c_H>0$. Then for every placement and all rates
\[\trel\ge\frac{3c_HN}{8(f^2+\Delta J^2)\Gamma},\qquad\tmix(\eta)\ge(1-2\eta)\frac{c_3N}\Gamma,\]
where
\[c_3=\frac{3c_H}4\cdot\frac{\min\bigl\{\frac1{2f},\frac1{4\sqrt3\,\Delta^2J}\bigr\}}{f+\sqrt3\,\Delta J},\]
and the first entry of the minimum is left out if $f=0$, the second if $J=0$.
\end{corollary}
\begin{proof}
Take $X=H$. The terms of $H$ are orthogonal, so $\norm H^2=\sum|f_i|^2+\sum\norm{h_e}^2$, and $n_jH$ is the sum of the terms that contain $j$, so $\norm{n_jH}^2\le f^2+\Delta J^2$. This gives the first bound.

A traceless Hermitian $4\times4$ matrix $h_e$ with largest eigenvalue $\lambda$ satisfies $\norm{h_e}^2\le3\lambda^2$, with the extreme case $(\lambda,\lambda,\lambda,-3\lambda)$. So the largest eigenvalue is at least $\norm{h_e}/\sqrt3$. Also $\opn{h_e}\le\sqrt3\norm{h_e}$, so $\opn{n_jH}\le f+\sqrt3\Delta J$. We need two lower bounds for $\opn H$.

(a) $\opn H\ge\sum_i|f_i|$. Let $\rho$ be the product state in which every spin points along its field, and $\rho'$ its copy with all Bloch vectors reversed. The replacement of all $\sigma$ by $-\sigma$ is an antiunitary symmetry, so $\rho'$ is a state. The two-body energies of $\rho$ and $\rho'$ agree and the field energies are $\pm\sum|f_i|$, so one of the two energies has modulus at least $\sum|f_i|$.

(b) $\opn H\ge\frac1{2\sqrt3\,\Delta^2}\sum_e\norm{h_e}$. Choose edges greedily by decreasing $\norm{h_e}$, and each time discard all edges that share a site with the chosen edge or are joined to it by an edge. Each discarded edge other than the chosen one contains one of the at most $2(\Delta-1)$ sites adjacent to the chosen edge, so at most $2\Delta(\Delta-1)+1\le2\Delta^2$ edges are removed per step, the chosen one included. The set $\mathcal M$ of chosen edges satisfies $\sum_{\mathcal M}\norm{h_e}\ge\frac1{2\Delta^2}\sum_e\norm{h_e}$. Take an eigenvector for the largest eigenvalue of $h_e$ on each $e\in\mathcal M$ and the completely mixed state on all other sites. Terms with a completely mixed site have energy 0, and no term joins two edges of $\mathcal M$. So the two-body energy is at least $\frac1{\sqrt3}\sum_{\mathcal M}\norm{h_e}$. The copy with $\sigma\to-\sigma$ has the same two-body energy and the opposite field energy, so one of the two states has total energy at least the two-body energy.

Now $c_HN\le f\sum|f_i|+J\sum\norm{h_e}$, so $\sum|f_i|\ge c_HN/(2f)$ or $\sum\norm{h_e}\ge c_HN/(2J)$. Insert this in Theorem \ref{low}.
\end{proof}

\begin{proposition}[current bound]\label{current}
Let $H=\sum_e\bigl(J_e(\sigma_i^x\sigma_k^x+\sigma_i^y\sigma_k^y)+J_e^z\sigma_i^z\sigma_k^z\bigr)$ plus fields along $z$, with $e=\{i,k\}$. Whatever the rates are,
\[\tmix(\eta)\ge\frac{(1-2\eta)(N-|S|)}{4\sum_{e\in\partial S}|J_e|},\]
where $\partial S$ is the set of edges between $S$ and its complement. For noise at one end of the uniform chain with coupling $J$ this gives $\tmix(\eta)\ge(1-2\eta)(N-1)/(4|J|)$.
\end{proposition}
\begin{proof}
Let $m'=\sum_{i\notin S}\sigma_i^z$ and start with all spins up. Only the terms $h_e$ with $e\in\partial S$ fail to commute with $m'$, and $\DD m'=0$. For such $e=\{i,k\}$ with $i\notin S$ we have $\opn{[h_e,\sigma_i^z]}=|J_e|\opn{2\sigma_i^x\sigma_k^y-2\sigma_i^y\sigma_k^x}=4|J_e|$. So $|\frac d{dt}\tr\rho_tm'|\le4\sum_{\partial S}|J_e|$. The initial value is $N-|S|$, and $|\tr\rho_tm'|\le2\eta(N-|S|)$ at $t=\tmix(\eta)$.
\end{proof}
That the gap cannot exceed the order $1/N$ for noise at the boundary only was argued before in \cite{znidaric}.

\subsection*{Fixed total rate}
If the total rate $\Gamma$ is fixed, noise of equal strength $\gamma=\Gamma/(3N)$ on every site is an easy choice; for $\trel$ it has the right order wherever the lower bounds above apply. Then $\DD\ge4\gamma$ on traceless operators, and for every $H$
\begin{equation}\label{even}
\trel\le\frac{3N\log2}{4\Gamma}<0.520\,\frac N\Gamma,\qquad\tmix(\eta)\le\frac{3N}{4\Gamma}\log\frac{N\log2}{2\eta^2}\quad\text{if }2\eta^2\le N\log2.
\end{equation}
For the second bound let $D(\rho)$ be the relative entropy of $\rho$ with respect to $2^{-N}$, with natural logarithm. By convexity $\frac d{dt}D(\rho_t)\le-4\gamma\sum_j(D(\rho_t)-D(E_j\rho_t))$, and $\sum_j(D(\rho)-D(E_j\rho))\ge D(\rho)$ by strong subadditivity; $H$ does not change $D$. So $D(\rho_t)\le e^{-4\gamma t}N\log2$, and $\frac12\norm{\rho-2^{-N}}_1\le(D(\rho)/2)^{1/2}$ by Pinsker's inequality.

With Corollary \ref{mag}, for conserved magnetisation the smallest $\trel$ over all placements lies between $0.375\,N/\Gamma$ and $0.520\,N/\Gamma$, and the smallest $\tmix$ between order $N/\Gamma$ and $(N/\Gamma)\log N$. Under the assumptions of Corollary \ref{nosym} the same orders hold without this symmetry, with other constants. This needs no theory of placement. Theorem \ref{main} adds the following.

\begin{corollary}[sparse patterns]\label{sparse}
Consider a family of systems as in Section \ref{setting} with uniformly bounded local constants, with {\rm(O)} for uniform $T$ and $\kappa$, and with $k\ge N/m_0$ noisy sites that all have the same strength $\gamma=\Gamma/(3k)$, where $\Gamma\le g_0N$. Then
\[\trel\le C\frac N\Gamma,\qquad\tmix(\eta)\le C\frac N\Gamma\Bigl(N+\log\frac1\eta\Bigr)\quad(0<\eta\le\tfrac12)\]
with $C$ independent of $N$, $\Gamma$ and $\eta$.
\end{corollary}
\begin{proof}
We have $\gamma\le g_0m_0/3$, so $\nu\ge c\gamma\ge c\,\Gamma/(3N)$ as in Corollary \ref{noise}. By Theorem \ref{main} $\trel\le\log(2\sqrt5)/\nu$, and Corollary \ref{mix} gives the second bound.
\end{proof}

So sparse patterns lose at most a constant factor in $\trel$ where the lower bounds above apply. For $\tmix$ a factor up to order $N$ remains between this bound and the lower bounds. In \cite{choe} the bound for quiet intervals of three spins at fixed total rate is $O(N^3(N+\log\frac1\eta))$.

A condition like $\Gamma\le g_0N$ is needed. For $H$ as in Section \ref{setting}, and as soon as there is a quiet region,
\[\trel\ge\frac1{2\sqrt\Lambda},\]
and $\Lambda$ does not contain the rates. Indeed, with $T=\trel<\infty$, Proposition \ref{nec} gives $\Ab\ge1/(4T^2)$ on traceless operators of one region, where $\NN=1$ and $\Ab\le\Lambda$ by Lemma \ref{l1}. So $\trel$ does not tend to 0 as $\Gamma\to\infty$ at fixed $N$, while $N/\Gamma$ does.

\section{Numerical checks}

We compared the statements with exact matrices for up to five spins, in floating point: Heisenberg patterns, a star, and random graphs with random couplings, fields and noise strengths, shared noisy sites included. The inequalities of Lemmas \ref{l1} to \ref{l3}, the comparison of norms and the decay in Theorem \ref{main} held in all cases. The proved rate $\nu$ is far below the true rate: by factors between $10^2$ and $3\cdot10^6$ for the uniform Heisenberg examples, and by up to $2\cdot10^{12}$ for the random ones. The theorem is about uniformity in $N$ and not about the size of the rate. The lower bounds of Section \ref{lower} and Proposition \ref{alt} were compared with examples in the same way. No proof uses these computations.

\section{Open questions}
\begin{enumerate}
\item Is $\tmix$ of order $\log N$ at fixed noise strength? For sparse patterns at fixed total rate, what is the order of $\tmix$ between $N/\Gamma$ and $N^2/\Gamma$?
\item If noisy sites are shared by regions, is the necessary condition in Proposition \ref{nec} also sufficient, or is (O) necessary? The two differ by the factor $\NN$.
\item Is (O) necessary for a uniform spectral gap when the prefactor may grow with $N$?
\item What happens for regions whose length grows with $N$? For noise at one end of a chain the lower bound in Proposition \ref{current} is of order $N$, and the upper bound in \cite{choe} is $\exp(O(N\log N))$ up to a polynomial factor.
\item Can the method treat stationary states other than the completely mixed one, or dephasing on a part of the sites together with motion inside the regions?
\end{enumerate}

\section*{Code}
Programs for the numerical checks are at \url{https://github.com/ssenge/LAIF}, folder \path{laif/partially-noisy-spin-systems-gap}.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{99}\raggedright
\bibitem{beer} K. Beer and D. Burgarth. Global zero-excitation state preparation through subsystem cooling. arXiv:2609.23960 (2026).
\bibitem{bbbg} D. Burgarth, S. Bose, C. Bruder and V. Giovannetti. Local controllability of quantum networks. Phys. Rev. A 79, 060305 (2009).
\bibitem{zf} D. Burgarth, D. D'Alessandro, L. Hogben, S. Severini and M. Young. Zero forcing, linear and quantum controllability for systems evolving on networks. IEEE Trans. Automat. Contr. 58, 2349--2354 (2013).
\bibitem{bg} D. Burgarth and V. Giovannetti. Full control by locally induced relaxation. Phys. Rev. Lett. 99, 100501 (2007).
\bibitem{carlen} E. A. Carlen, D. A. Huse and J. L. Lebowitz. Stationary states of boundary-driven quantum systems: Some exact results. Phys. Rev. A 111, 012210 (2025).
\bibitem{choe} M. Choe and M.-J. Kang. Noise placement and global mixing in open quantum systems. arXiv:2612.13133 (2026).
\bibitem{fang} D. Fang, J. Lu and Y. Tong. Mixing time of open quantum systems via hypocoercivity. Phys. Rev. Lett. 134, 140405 (2025).
\bibitem{li} B. Li and J. Lu. Speeding up quantum Markov processes through lifting. arXiv:2505.12187 (2025).
\bibitem{own} S. Senge. How fast do interacting spins forget under dephasing? Bounds that do not depend on the size. LAIF repository (2026), not refereed. \url{https://github.com/ssenge/LAIF}, folder \path{laif/dephased-spin-systems-gap}.
\bibitem{wolff} L. H. Wolff, D. Malz and R. Trivedi. Contractivity of time-dependent driven-dissipative systems. arXiv:2602.16067 (2026).
\bibitem{zhou} Y.-N. Zhou. Universal predictors for mixing time more than Liouvillian gap. arXiv:2601.06256 (2026).
\bibitem{znidaric} M. \v Znidari\v c. Relaxation times of dissipative many-body quantum systems. Phys. Rev. E 92, 042143 (2015).
\end{thebibliography}
\end{document}